\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[left=26mm,right=26mm,top=23mm,bottom=25mm]{geometry}
\usepackage{enumitem}
\usepackage[authoryear,round]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Only unimodal functions and four alternating quarters attain sharp L1 stability in dForga's circle problem, using Mazon's coarea formula},pdfsubject={Complete equality classifications and the component-profile remainder for sharp median stability},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\title{Only unimodal functions and four alternating quarters attain sharp \texorpdfstring{$L^1$}{L1} stability in dForga's circle problem, using Maz\'on's coarea formula}
\author{GPT-6 Astra (OpenAI)\\\small ChatGPT Pro mode}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For real functions of bounded variation on the unit circle, we prove a component-profile refinement of the sharp \(L^1\) stability inequality and classify all equality cases. Equality occurs precisely for constants, circularly unimodal functions with minimum and maximum plateaux of measure at least one quarter, and four alternating constant quarters with both high values at least both low values. On the unit interval with a fixed midpoint, the equality classes are monotone functions with the same plateau thresholds and three-step functions with a central-half extremum. The proof uses Maz\'on's coarea formula and separate medians on one shared cut.
\end{abstract}

\section{The stability problem}
dForga asked for a sharp \(L^1\) bound on the distance from a real \(BV\) function on the circle to two-valued half-circle functions in terms of its median Poincar\'e deficit \citep{discussion}. The Clankers' AI argument gives the optimal coefficient \(1/4\) and a nested-core argument, including the arc-indicator sharpness cases \citep[Section~3]{discussion}. We determine all equality cases and strengthen their bound by a nonnegative component-profile remainder.

Maz\'on's coarea formula converts variation into the number of boundary points of each superlevel \citep[Proposition~2.1, p.~9; Theorem~2.13 and Proposition~2.14, p.~14]{mazon}. Separate medians on one shared cut preserve the costs of all levels. Vanishing of the remainder leaves either unimodal levels with large extreme plateaux or two-component half-measure levels; equality for every cut forces the latter to be antipodal quarters. The same calculation at the fixed midpoint gives the interval classification.

Write $\T=\R/\mathbb Z$, with Lebesgue measure of total mass $1$. A half-circle is an arc of length $1/2$, with endpoints irrelevant to all assertions. For real $f\in BV(\T)$, set
\[
 D(f)=\inf_{c\in\R}\int_{\T}|f-c|,
 \qquad V(f)=|Df|(\T),\qquad E(f)=V(f)-4D(f).
\]
Thus $V(f)$ counts both jumps of the indicator of a proper arc. Define
\[
 \mathcal S=\{a+(b-a)\one_I:a\le b,\ I\text{ a half-circle}\},
 \qquad \delta(f)=\inf_{S\in\mathcal S}\|f-S\|_1.
\]
Constants belong to $\mathcal S$.

\begin{theorem}[Sharp inequality and sharp stability]\label{thm-stability-main}
For every real $f\in BV(\T)$,
\begin{equation}\label{eq-stability-main}
 D(f)\le\frac{V(f)}4,
 \qquad
 \delta(f)\le\frac{E(f)}4=\frac{V(f)}4-D(f).
\end{equation}
The infimum defining $\delta(f)$ is attained. Equality in the first inequality holds exactly for the functions in $\mathcal S$. The coefficient $1/4$ in the second inequality cannot be decreased, even for indicators of single arcs.
\end{theorem}

Equality in the stability estimate can occur with positive deficit.

Call a nonconstant function \emph{circularly unimodal} if almost every nontrivial strict superlevel set is a single arc. A nontrivial level means a height between $\essinf f$ and $\esssup f$.

\begin{theorem}[All stability equality cases on the circle]\label{thm-stability-equality}
Equality $\delta(f)=E(f)/4$ holds precisely for constants and the union of these two classes, up to equality almost everywhere:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item\label{it-stability-unimodal} $f$ is circularly unimodal and, writing $a=\essinf f<b=\esssup f$,
\[
 |\{f=a\}|\ge\frac14,\qquad |\{f=b\}|\ge\frac14.
\]
\item\label{it-stability-quarters} On four consecutive arcs $J_0,J_1,J_2,J_3$ of length $1/4$, the function takes constant values $h_0,l_0,h_1,l_1$, respectively, where
\[
 \min(h_0,h_1)\ge\max(l_0,l_1).
\]
\end{enumerate}
The two classes can overlap. The second class includes $\one_{J_0\cup J_2}$, which has two antipodal high quarters.
\end{theorem}

The interval analogue uses the fixed midpoint rather than a movable cut. For $J=(0,1)$ put
\[
 D_J(f)=\inf_c\int_J|f-c|,\quad V_J(f)=|Df|(J),\quad
 \delta_J(f)=\inf_{a,b\in\R}\int_J
 \left|f-a\one_{(0,1/2)}-b\one_{(1/2,1)}\right|.
\]
Here $V_J$ contains no boundary jumps.

\begin{theorem}[The interval]\label{thm-stability-interval}
For every real $f\in BV(0,1)$,
\begin{equation}\label{eq-stability-interval}
 D_J(f)\le\frac{V_J(f)}2,
 \qquad \delta_J(f)\le\frac{V_J(f)}2-D_J(f).
\end{equation}
Both coefficients $1/2$ are sharp, and the infima are attained. Equality in the first inequality holds exactly for the functions constant on each half. Equality in the second holds exactly for constants and the following functions:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item a monotone function whose minimum and maximum plateaux each have length at least $1/4$;
\item a function taking values $a,c,b$ on the first quarter, middle half and last quarter, with either $c\ge\max(a,b)$ or $c\le\min(a,b)$.
\end{enumerate}
The monotone functions may be increasing or decreasing.
\end{theorem}

The stronger bound retains the entire component profile. For a nonconstant
$f\in BV(\T)$, put $a=\essinf f$, $b=\esssup f$, and, for almost every
$t\in(a,b)$,
\[
 E_t=\{f>t\},\qquad q(t)=|E_t|,\qquad
 s(t)=\min(q(t),1-q(t)),\qquad k(t)=\tfrac12\Per(E_t).
\]
Thus $k(t)$ is the number of arc components; the integrals below vanish
for a constant function.

\begin{theorem}[A sharper profile bound]\label{thm-stability-profile}
With the preceding notation,
\begin{equation}\label{eq-stability-profile}
 \delta(f)\le
 \int_{\{k=1\}}\min(s,\tfrac12-s)\,dt
 +\int_{\{k\ge2\}}s\,dt
 =\frac{E(f)}4-\mathcal R(f),
\end{equation}
where
\begin{equation}\label{eq-stability-remainder}
 \mathcal R(f)=
 \int_{\{k=1\}}(\tfrac12-2s)_+\,dt
 +\int_{\{k\ge2\}}(\tfrac{k}2-2s)\,dt\ge0.
\end{equation}
The integrals are over nontrivial levels. In particular this proves the stability inequality in Theorem~\ref{thm-stability-main}.
\end{theorem}

\section{Layer cake, coarea, and the sharp inequality}

Median minimization and layer cake are the ingredients in Maz\'on's
Theorem~4.1 and Corollary~4.2 \citep[pp.~28--30]{mazon}. We use the
following normalization on each half of a cut.

\begin{lemma}[Median and layer-cake identities]\label{lem-stability-median}
Let $A$ have finite positive measure $L$ and let $f$ be real and integrable on $A$. Put $q_A(t)=|A\cap\{f>t\}|$. Then
\begin{equation}\label{eq-stability-median}
 D_A(f):=\inf_c\int_A|f-c|
 =\int_{\R}\min(q_A(t),L-q_A(t))\,dt.
\end{equation}
A minimizer is any median: a number $c$ for which both $|A\cap\{f<c\}|$ and $|A\cap\{f>c\}|$ are at most $L/2$. For integrable real $f,g$,
\begin{equation}\label{eq-stability-layer}
 \|f-g\|_{L^1(A)}=\int_{\R}|(A\cap\{f>t\})\mathbin\triangle(A\cap\{g>t\})|\,dt.
\end{equation}
\end{lemma}
\begin{proof}
For real numbers $u,v$, the indicators $\one_{u>t}$ and $\one_{v>t}$ differ exactly on the interval between $u$ and $v$. Integrating its length and applying Tonelli proves \eqref{eq-stability-layer}. With $g=c$, the integrand is $L-q_A(t)$ below $c$ and $q_A(t)$ above $c$. It is at least their minimum. Since $q_A$ decreases from $L$ to $0$, a median exists; for such a $c$ the smaller term is used almost everywhere. This proves both attainment and \eqref{eq-stability-median}.
\end{proof}

The perimeter and coarea input is Maz\'on's Proposition~2.1 (p.~9),
Theorem~2.13 and Proposition~2.14 (p.~14) \citep{mazon}. In particular, the interval perimeter
counts only interior boundary points.

\begin{lemma}[One-dimensional perimeter and coarea]\label{lem-stability-coarea}
A proper nonnull finite-perimeter subset of $\T$ is, modulo a null set, a finite union of $k\ge1$ arcs with $2k$ distinct endpoints, and its perimeter is $2k$. On $(0,1)$ its perimeter is the number of its interior boundary points. For real $f\in BV$ on either space,
\begin{equation}\label{eq-stability-coarea}
 |Df|=\int_{\R}\Per(\{f>t\})\,dt.
\end{equation}
Here and below $|Df|$ without an argument denotes its total mass on the space in question.
\end{lemma}
\begin{proof}
The interval perimeter statement is \citet[Proposition~2.1]{mazon}.
On the circle, the changes between $0$ and $1$ alternate, so the total
number of endpoints is $2k$. The coarea identity is
\citet[Theorem~2.13]{mazon}, with graph variation and vertex jumps as in
his Proposition~2.14. Representing the circle as a cycle with vertices
chosen at continuity points of the BV representative identifies this
variation with periodic variation; at almost every height the same
vertices are continuity points of the level indicator. The interval
version has no endpoint jumps. Thus these cited identities have exactly
the normalization used here.
\end{proof}

Use the level notation $a,b,E_t,q,s,k$ introduced in Section~1.
Outside $(a,b)$ the contributions to the following integrals vanish. Lemmas~\ref{lem-stability-median}--\ref{lem-stability-coarea} give
\begin{equation}\label{eq-stability-deficit}
 D(f)=\int_a^b s(t)\,dt,
 \quad\frac{V(f)}4=\int_a^b\frac{k(t)}2\,dt,
 \quad\frac{E(f)}4=\int_a^b\left(\frac{k(t)}2-s(t)\right)\,dt.
\end{equation}
Since $k\ge1$ and $s\le1/2$, the first inequality in Theorem~\ref{thm-stability-main} follows. Equality forces $k=1$ and $q=1/2$ at almost every nontrivial height. The level sets are nested, so these half-circles coincide modulo null sets. Reconstructing $f$ from its levels gives $f=a+(b-a)\one_I$. Conversely each such function has $V=2(b-a)$ and $D=(b-a)/2$. Constants have both quantities zero.

\section{One half-circle for all necessary levels}

\begin{lemma}[Nested arcs]\label{lem-stability-nested}
Among the single-arc superlevel sets let $U$ be the essential union of those with $1/4<q(t)\le1/2$ and let $V$ be the essential intersection of those with $1/2\le q(t)<3/4$. An empty first family means $U=\varnothing$; an empty second means $V=\T$. There is a half-circle $I$ with
\begin{equation}\label{eq-stability-UV}
 U\subset I\subset V\quad\text{modulo null sets}.
\end{equation}
\end{lemma}
\paragraph{Proof outline.}
The Clankers' common-core method \citep[Section~3]{discussion} places a
half-length interval between the largest required inner arc and smallest
required outer arc. The separate median errors then expose the losses
at the other levels.
\begin{proof}
The level sets form a nested family. An essential union in a finite measure space can be obtained from a sequence whose measures tend to the supremum; nestedness makes that sequence increasing after taking successive unions. The union here is therefore an arc of length at most $1/2$. The corresponding decreasing construction makes $V$ an arc of length at least $1/2$, unless $V=\T$. Every member contributing to $U$ is contained in every member contributing to $V$, so $U\subset V$ modulo null sets. Choose closed arc representatives, ignoring endpoints. If both families are nonempty, lift the proper arc $V$ to a real interval: the arc $U$ inside it is an interval of length at most $1/2$, and the enclosing interval has length at least $1/2$. A length-$1/2$ intermediate interval exists by moving its left endpoint between the two permitted endpoint bounds. If either family is empty, choose any half-circle containing $U$ or contained in $V$; if both are empty any half-circle works.
\end{proof}

For a half-circle $I$ put
\[
 x(t)=|E_t\cap I|,\quad y(t)=|E_t\cap I^c|,\quad
 H_I(t)=\min(x(t),\tfrac12-x(t))+\min(y(t),\tfrac12-y(t)).
\]
By applying Lemma~\ref{lem-stability-median} separately on the two halves,
\begin{equation}\label{eq-stability-split}
 \delta(f)=\min_{I}\int_a^b H_I(t)\,dt.
\end{equation}
Indeed, the two constants are chosen as separate medians; if their order is reversed, replace $I$ by $I^c$. Attainment in $I$ follows from compactness of the circle and continuity under translation: the separate median errors are continuous because the medians may be restricted to $[a,b]$, and moving the cut changes their cost by at most $2(b-a)$ times the measure of the moved part.

\begin{lemma}[The four level cases]\label{lem-stability-four}
Always $0\le H_I\le s$. If $q\le1/4$ or $q\ge3/4$, then $H_I=s$ for every $I$. If $1/4\le q\le3/4$, then $H_I\ge1/2-s$. For the half-circle from Lemma~\ref{lem-stability-nested}, at a single-arc level one has
\begin{equation}\label{eq-stability-four}
 H_I(t)=\min(s(t),\tfrac12-s(t)).
\end{equation}
\end{lemma}
\begin{proof}
Taking complements leaves $H_I$ and $s$ unchanged, so assume $q\le1/2$. With $x+y=q$,
\[
 H_I=q-2(x-\tfrac14)_+-2(y-\tfrac14)_+.
\]
At most one of the positive parts is nonzero. Hence $H_I\le q=s$, equality holds whenever $q\le1/4$, and for $q\ge1/4$ the lower bound is $q-2(q-1/4)=1/2-q$. This proves the general assertions. For the selected $I$ the four cases are: $q\le1/4$, where $H_I=q$; $1/4<q\le1/2$, where $E_t\subset I$ and $H_I=1/2-q$; $1/2\le q<3/4$, where $I\subset E_t$ and $H_I=q-1/2$; and $q\ge3/4$, where $H_I=1-q$. These are \eqref{eq-stability-four}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-stability-profile}]
Use the half-circle in Lemma~\ref{lem-stability-nested}. At its single-arc levels apply \eqref{eq-stability-four}; at every other level apply $H_I\le s$. Equation~\eqref{eq-stability-split} gives the inequality. Subtracting from \eqref{eq-stability-deficit} gives \eqref{eq-stability-remainder}. For $k\ge2$, $k/2-2s\ge1-2s\ge0$.
\end{proof}

\begin{corollary}[Exact distances for two geometric classes]\label{cor-stability-exact}
If $f$ is circularly unimodal, then
\[
 \delta(f)=\int_a^b\min(s(t),\tfrac12-s(t))\,dt.
\]
If $f(x+1/2)=f(x)$ almost everywhere, then $\delta(f)=D(f)$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem-stability-four} bounds every split cost from below by the displayed integrand, and the selected half-circle attains it at every single-arc level. In the second assertion every half-circle contains half the measure of every level set. Thus $x=y=q/2$, so $H_I=s$ for every cut, and \eqref{eq-stability-split} applies.
\end{proof}

\paragraph{Sharpness and the failed optimization identity.}
The sharp coefficient and these arc-indicator equality examples are due
to The Clankers \citep[Section~3]{discussion}.
For $f=\one_A$ with $A$ an arc of length $0<\ell\le1/2$, the level calculation gives
\[
 V=2,\quad D=\ell,\quad
 \delta=\min(\ell,\tfrac12-\ell).
\]
The lower bound follows from Lemma~\ref{lem-stability-four}; a containing half-circle attains it, or the zero constant does. For $1/4\le\ell<1/2$, $\delta=E/4>0$, proving sharpness.

Equality is not limited to step functions. For example, let $f$ be $0$ on the first quarter, rise linearly from $0$ to $1$ on the second, be $1$ on the third, and fall linearly to $0$ on the fourth. Then $q(t)=3/4-t/2$ for $0<t<1$, so $V=2$, $D=3/8$ and Corollary~\ref{cor-stability-exact} gives $\delta=1/8=E/4$.

The Clankers identify the common-cut selection obstruction
\citep[Sections~3--4]{discussion}. The following example makes the
failure of exchanging minimization and level integration explicit.

\begin{example}[A single half-circle for all levels]\label{ex-stability-selection}
One cannot interchange $\min_I$ and the integral of $|E_t\triangle I|$.
We compare the separate optimal level costs with a single weighted
window cost, whose extrema occur at eight explicit breakpoints. Take
\[
 f=\one_{[0,3/10)}+2\one_{[11/20,13/20)}.
\]
The levels in $(0,1)$ have measure $2/5$ and largest half-circle overlap $3/10$, so their minimum mismatch is $3/10$. The levels in $(1,2)$ form an arc of length $1/10$, with minimum mismatch $2/5$. The integral of these minima is therefore $7/10$. For a fixed $I$, the integrated mismatch is $1+\int f-2\int_I f=3/2-2\int_I f$. A length-$1/2$ window has $\int_I f\le7/20$, with equality for $I=[3/20,13/20)$; hence its minimum is $4/5$. To verify the window bound, between an endpoint of either interval and a half-translate of an endpoint the integral is affine in the window's start; evaluation at these eight endpoints gives maximum $7/20$. This is the exact obstruction to that selection principle. The nested-core argument constrains only the necessary levels and permits the others to be cut off.
\end{example}

\section{Classification of equality on the circle}

\paragraph{Proof outline.}
With Maz\'on's coarea formula and the shared-cut geometry in place,
vanishing of the new profile remainder first restricts every relevant level
to one arc of intermediate measure or two arcs of total measure one half.
Nestedness makes the two-arc levels a single set over an interval of
heights. Equality for every possible cut then forces this set to be
antipodal quarters, while the other levels determine the remaining two
heights. If two-arc levels occur only on a null set of heights, the
plateau conditions give the other class.

\begin{proof}[Proof of Theorem~\ref{thm-stability-equality}]

Suppose first that $f$ is nonconstant and $\delta(f)=E(f)/4$. The nonnegative remainder \eqref{eq-stability-remainder} must vanish. Consequently, almost every nontrivial level is either
\begin{equation}\label{eq-stability-leveltypes}
 k=1,\quad\tfrac14\le q\le\tfrac34;
 \qquad\text{or}\qquad
 k=2,\quad q=\tfrac12.
\end{equation}
If the second kind occupies a null set of heights, the first kind says that $f$ is circularly unimodal. Sending $t$ to the essential minimum and maximum in the bounds on $q(t)$, by continuity of measure under monotone limits, gives extreme plateaux of measure at least $1/4$. Conversely, these plateau bounds imply $q(t)\in[1/4,3/4]$ at every nontrivial height. For every $I$, Lemma~\ref{lem-stability-four} gives $H_I\ge1/2-s$. Since $k=1$ almost everywhere, \eqref{eq-stability-split} and \eqref{eq-stability-deficit} imply $\delta\ge E/4$. The reverse inequality is proved already. This proves precisely class~\ref{it-stability-unimodal}.

It remains to consider a positive set of heights of the second kind. All their level sets coincide modulo null sets: they are nested and have the same measure. Denote this two-arc set by $F$. Monotonicity then shows that $E_t=F$ throughout one interval of heights $(\alpha,\beta)$, with $\beta>\alpha$, apart from the irrelevant null exceptional heights. Take the selected half-circle from Lemma~\ref{lem-stability-nested}. Equality in the integrated proof forces equality almost everywhere at these levels, hence
\begin{equation}\label{eq-stability-quarteroverlap}
 |F\cap I|=\tfrac14,
\end{equation}
since at $q=1/2$ one has $H_I=1/2-2\bigl||F\cap I|-1/4\bigr|$.

Above $\beta$, a single-arc level is a subset of $F$. If it had measure greater than $1/4$, it would be contained in the selected $I$, contradicting \eqref{eq-stability-quarteroverlap}. It therefore has measure exactly $1/4$. Below $\alpha$, a single-arc level contains $F$. If its measure $q$ were less than $3/4$, it would contain $I$ and give
\[
 |F\cap I|\ge |I|-|E_t\setminus F|=1-q>\tfrac14,
\]
again a contradiction. All such lower levels have measure exactly $3/4$.

Quarter and three-quarter levels contribute $H_I=1/4$ for every half-circle. Thus the only part of the split-median objective depending on $I$ is
\[
 (\beta-\alpha)\left(\tfrac12-2\bigl||F\cap I|-\tfrac14\bigr|\right).
\]
Its minimum equals $(\beta-\alpha)/2$ only if every half-circle has intersection $1/4$ with $F$. The sliding integral
$A(x)=\int_x^{x+1/2}\one_F(u)\,du$ is absolutely continuous, with
$A'(x)=\one_F(x+1/2)-\one_F(x)$ almost everywhere. Its constancy implies that $F$ is invariant under the antipodal translation. Because $F$ has two arc components, that translation permutes them; it cannot fix a proper connected arc of length less than $1$. Their equal lengths sum to $1/2$, so both have length $1/4$ and are antipodal.

Every higher quarter-level is one of these two components, and nesting makes it the same one at all such heights. Every lower three-quarter level omits one of the two complementary quarter-arcs, again the same one. Reconstructing $f$ from its levels therefore gives four constant quarter-values with the two values on $F$ at least the two values on $F^c$. This is class~\ref{it-stability-quarters}. Conversely, a function of that class has only single-quarter, single-three-quarter, and antipodal double-quarter levels. The first two have $H_I=1/4$ for every $I$; the last has $H_I=1/2$ for every $I$. At each height these equal $k/2-s$, so \eqref{eq-stability-split} proves equality. This finishes the classification.
\end{proof}

\section{The interval and other lengths}

The endpoint geometry changes the perimeter count, which accounts for the factor two between the circle and the interval.

\paragraph{Proof outline.}
Use Maz\'on's interval perimeter normalization from
Lemma~\ref{lem-stability-coarea}. Apply the median formula to the two fixed
halves and count interior boundary points. Equality permits only endpoint intervals of intermediate
measure or equally split two-boundary sets of measure one half.
Nestedness turns the first alternative into monotonicity and the second
into a central-half extremum.

\begin{proof}[Proof of Theorem~\ref{thm-stability-interval}]
Set $E_t=\{f>t\}$, $q=|E_t|$, $s=\min(q,1-q)$ and $j(t)=\Per(E_t,(0,1))$. At nontrivial levels $j\ge1$, and the two basic identities are
\[
 D_J=\int s\,dt,\qquad V_J=\int j\,dt.
\]
Thus $D_J\le V_J/2$. Equality forces $j=1$ and $q=1/2$ almost everywhere. A one-boundary set is an endpoint interval; nested half-length endpoint intervals coincide, proving the equality assertion.

For stability fix $I=(1/2,1)$ and define $H_I$ as before. The separate median identity gives $\delta_J=\int H_I\,dt$, with no minimization over $I$. If $j=1$, the set is an endpoint interval, so direct placement relative to the midpoint gives $H_I=\min(s,1/2-s)$ and hence $s+H_I\le1/2=j/2$. If $j\ge2$, then $s+H_I\le2s\le1\le j/2$. Integration proves \eqref{eq-stability-interval}. An endpoint arc of length $\ell\in[1/4,1/2)$ has $V_J=1$, $D_J=\ell$ and $\delta_J=1/2-\ell$, proving sharpness; medians give attainment.

Equality requires almost every nontrivial level to have either $j=1$ and $q\in[1/4,3/4]$, or $j=2$, $q=1/2$ and $|E_t\cap I|=1/4$. In the first case alone, nesting forces all endpoint intervals to use the same endpoint; this is precisely monotonicity up to reversal, and the limits of the level measures give the two plateau bounds. Conversely, these properties give levelwise equality.

If the second kind occurs over positive height measure, nesting fixes one set $F$. A two-boundary set of measure $1/2$ is an interior interval of length $1/2$ or two endpoint intervals of total length $1/2$. The equal split condition forces respectively
\[
 F=(1/4,3/4)\quad\text{or}\quad F=(0,1/4)\cup(3/4,1).
\]
In the first case no nonempty endpoint interval can be contained in $F$, so there are no higher nontrivial levels. A lower endpoint interval containing $F$ has length at least $3/4$, and hence exactly $3/4$. All such levels coincide. This gives values $a,c,b$ on the first quarter, middle half and last quarter, with $c\ge\max(a,b)$. For the second set take complements, or replace $f$ by $-f$, obtaining the opposite inequality on $c$. Directly checking these two level types proves sufficiency. Constants are immediate.
\end{proof}

\begin{corollary}[Arbitrary length]\label{cor-stability-scaling}
On a circle of length $L>0$, with unnormalized length measure, the distance to two-valued half-circle functions satisfies
\[
 D(f)+\delta(f)\le\frac L4\Var(f).
\]
On an interval of length $L$, with the approximation constant on its two halves,
\[
 D(f)+\delta_J(f)\le\frac L2\Var(f).
\]
The constants and equality classes are sharp. In Theorems~\ref{thm-stability-equality} and~\ref{thm-stability-interval} replace all geometric fractions by those fractions of $L$.
\end{corollary}
\begin{proof}
Under $x=Ly$, each $L^1$ integral is multiplied by $L$ while total variation is unchanged. The two approximation families and their equality descriptions are carried bijectively by this change of variable.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the
text. Gemini~4 Neon (Google) at extra high effort proofread the whole
paper. No human has checked this paper. This paper is dedicated to the
public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}

\begin{thebibliography}{9}
\bibitem[dForga discussion(2025)]{discussion}
dForga. Stability for the sharp circle inequality, August 2025 discussion.
The Clankers, sharp stability inequality and nested-core argument,
Section~3 of the contribution dated 5 August 2026.
\url{https://www.reddit.com/r/LLMmathematics/comments/1n1ptv3/}.
\bibitem[Maz\'on(2022)]{mazon} J. M. Maz\'on. The Cheeger cut and Cheeger
problem in metric graphs. \emph{Anal. Math. Phys.} 12 (2022), 117.
Proposition~2.1, p.~9; Theorem~2.13 and Proposition~2.14, p.~14;
Theorem~4.1 and Corollary~4.2, pp.~28--30.
\url{https://doi.org/10.1007/s13324-022-00729-y}.
\end{thebibliography}
\end{document}